\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[margin=25mm,top=26mm,bottom=26mm,headheight=14pt,headsep=5mm,footskip=11mm]{geometry}
\usepackage{enumitem,needspace,xcolor,fancyhdr}
\definecolor{ink}{HTML}{1D4655}
\usepackage[colorlinks=true,allcolors=ink,linktoc=all,bookmarksnumbered=true,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Independent constants in Reiter's monomial norm equation},
  pdfauthor={Qian Feng},pdflang={en}}
\setlist[enumerate]{leftmargin=2.2em,itemsep=2pt,topsep=4pt}
\setlist[itemize]{leftmargin=2em,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[3]
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Ftwo}{\mathbb F_2}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\divisor}{\operatorname{div}}
\newcommand{\Div}{\operatorname{Div}}
\newcommand{\Pic}{\operatorname{Pic}}
\title{Independent constants in Reiter's\\monomial norm equation}
\author{Qian Feng}
\date{\normalsize 18 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Fix a nonzero polynomial \(D\in\Q[x]\) and consider identities
\(A^2-DB^2=cx^e\), where \(A,B\in\Q[x]\), \(c\in\Q^\times\), and
\(e\ge0\). Let \(W_D\) be the span of the square classes of \(|c|\)
arising from these identities. We prove that \(\dim_{\Ftwo}W_D\le2\),
unless \(D=d x^{2r}\) for some \(d\in\Q^\times\) and \(r\ge0\).
In this exceptional case, \(W_D\) has infinite dimension, but every
nonzero rational specialization defines the fixed field
\(\Q(\sqrt d)\). Thus three independent constants cannot arise from
nonexceptional \(D\). We describe the group of Laurent-polynomial
solutions modulo rational monomials by divisor classes on the
normalization together with a congruence modulo the conductor. For
squarefree quadratic \(D\), we compute \(W_D\) explicitly and construct
examples in every genus that realize any prescribed pair of independent
positive rational square classes.
\end{abstract}

\section{The norm equation}

Reiter introduced the monomial norm equation in connection with
constructions of real quadratic fields having large fundamental units
\cite{reiter1985,yamamoto}. In the setting \(x\nmid D\), he asked whether a single nonconstant
polynomial \(D\) could yield three quadratically independent constants
\cite[p.~763]{reiter1985}. In his terminology
\cite[Definition~1.6, p.~756]{reiter1985}, nonzero constants
\(c_1,\dots,c_n\) are quadratically independent when
\[
 [\Q(\sqrt{|c_1|},\dots,\sqrt{|c_n|}):\Q]=2^n,
\]
equivalently, their square classes are linearly independent over
\(\Ftwo\). When \(x\nmid D\), Reiter gave a degree-dependent bound involving
the power of 2 dividing \(\deg D\)
\cite[Theorem~2.2 and Corollary~2.3]{reiter1985}. The 1985 paper also
quotes, without proof, Theorem~2.4 of Reiter's dissertation, which states
that at most one independent constant occurs when every \(B_i=1\)
\cite[p.~763]{reiter1985}. See also the dissertation itself
\cite{reiter1984}. His 1988 note
\cite{reiter1988} presents APL procedures for sparse polynomial
arithmetic and illustrates coefficient elimination in a quartic
constant-norm equation. Here we study the square-class rank for arbitrary
polynomial coefficients \(B_i\), including when \(x\mid D\), and
identify the exceptional family in which the rank is unbounded.

\begin{theorem}\label{thm:main}
For \(D\in\Q[x]\setminus\{0\}\), let \(W_D\) be the span in
\(\Q^\times/\Q^{\times2}\) of the classes \([|c|]\) arising from
\begin{equation}\label{eq:norm}
 A^2-DB^2=cx^e,\qquad A,B\in\Q[x],\quad c\in\Q^\times,\quad e\in\Z_{\ge0}.
\end{equation}
If \(D\) is not of the form \(d x^{2r}\) with \(d\in\Q^\times\) and
\(r\in\Z_{\ge0}\), then \(\dim_{\Ftwo} W_D\le2\).
If \(D=d x^{2r}\), then \(W_D\) has infinite dimension, and
\(\Q(\sqrt{D(t)})=\Q(\sqrt d)\) for every \(t\in\Q^\times\).
The bound of two is attained by a squarefree quadratic.
\end{theorem}

The exceptional family is essential to the classification. It gives
infinitely many independent constants, while every nonzero rational
specialization defines the same quadratic field. Thus three independent
constants cannot arise for nonexceptional \(D\), and the unbounded rank
in the exceptional case does not produce infinitely many distinct
specialization fields.

The proof first identifies polynomial solutions with units in an order
inside the normalization of the quadratic function field. The divisor
group supported above \(0\) and \(\infty\) gives the rank bound, while
reduction modulo the conductor accounts for repeated factors of \(D\).
We then treat geometrically square polynomials, compute the classes for
squarefree quadratics, and give consequences for specialization. The
quadratic examples realize any prescribed pair of independent positive
rational square classes, and substitutions produce examples in every
genus.

\section{The divisor group and the polynomial condition}
\label{sec:divisors}

Write \(D=G^2q\) with \(G,q\in\Q[x]\) and \(q\) squarefree. In this
section \(q\) is nonconstant, equivalently \(D\) is nonsquare in
\(\overline{\Q}(x)\). Put
\[
 R=\Q[x,x^{-1}],\qquad L=\Q(x)(z),\qquad z^2=q,\qquad S=R[z].
\]
The involution \(\sigma\) of \(L/\Q(x)\) sends \(z\) to \(-z\).
The smooth projective curve \(C\) with function field \(L\) is
geometrically integral. In particular, the functions with zero divisor
on \(C\) are the elements of \(\Q^\times\). The ring \(S\) is the
integral closure of \(R\) in \(L\). Indeed, the equation \(z^2=q(x)\)
is smooth on \(x\ne0\), since \(q\) and its derivative have no common root.

The relevant subring is \(R+GS=R\oplus G Rz\). Its conductor in \(S\)
is \(GS\). Indeed, if \(a+bz\) and \(z(a+bz)\) both lie in \(R+GS\),
then \(a,b\in GR\). Conversely \(GS\) is an ideal of \(S\) contained
in the subring. An element \(u=A+GBz\) of the subring is a unit
precisely when
\[
 N(u)=u\,\sigma(u)\in R^\times=\Q^\times x^{\Z}.
\]
The forward implication follows by taking norms, and the converse
follows from \(u^{-1}=\sigma(u)/N(u)\). Multiplying \(u\) by a
sufficiently large power \(x^m\) clears Laurent denominators,
increases the norm exponent by \(2m\), and leaves the constant
unchanged. Consequently the homomorphism
\begin{equation}\label{eq:class-map}
 (R+GS)^\times/R^\times\longrightarrow
       \Q^\times/\Q^{\times2}\times \Ftwo,\qquad
 u\longmapsto ([c],\,e\bmod 2),\qquad N(u)=cx^e,
\end{equation}
gives exactly the signed square classes and exponent parities in
\eqref{eq:norm}. Multiplication by \(a x^m\in R^\times\) multiplies
the norm by \(a^2x^{2m}\), so the map is well defined. Its first
component followed by \([c]\mapsto[|c|]\) has image \(W_D\).
In particular every class in the span \(W_D\) is itself realized.

Let \(\Sigma\) be the set of closed points of \(C\) above \(0\) and
\(\infty\). Use degrees over \(\Q\) for divisors. Define
\[
 H=\Div^0_{\Sigma}(C)/\langle\divisor(x)\rangle,\qquad
 \Lambda=\ker\!\left(H\longrightarrow\Pic^0(C)\right).
\]
Here \(\Div^0_\Sigma(C)\) is the group of degree-zero divisors
supported on \(\Sigma\), and \(\Pic^0(C)\) is the group of
degree-zero divisor classes on \(C\) over \(\Q\), with rational
principal divisors identified with zero.

\begin{proposition}\label{prop:lattice}
The divisor map identifies \(S^\times/R^\times\) with \(\Lambda\).
Under this identification, the group in \eqref{eq:class-map} is
\begin{equation}\label{eq:kernel}
 \ker\!\left(
  \Lambda\longrightarrow (S/GS)^\times/(R/GR)^\times
 \right),
 \qquad [\divisor(u)]\longmapsto [u\bmod GS].
\end{equation}
For \(G\in R^\times\), the target is taken to be trivial.
\end{proposition}

\begin{proof}
The units on \(C\setminus\Sigma\) are exactly the rational functions
whose divisors are supported on \(\Sigma\). They form \(S^\times\).
The divisor map has kernel \(\Q^\times\) and image the principal
divisors supported on \(\Sigma\). Modding out by \(x^\Z\) gives the
first assertion.

Suppose \(G\notin R^\times\). An element \(u\in S^\times\) has
norm in \(R^\times\) because both \(u\) and \(u^{-1}\) have norms
in \(R\). Thus it is in \((R+GS)^\times\) exactly when it lies in
\(R+GS\). Membership means its reduction modulo \(GS\) is scalar
over \(R/GR\). Such a scalar is a unit in \(R/GR\), since
\(S/GS\) is free over \(R/GR\) with basis \(1,z\). The image of
\(R^\times\) is scalar, so reduction gives the asserted map on
\(\Lambda\) and the asserted kernel.
\end{proof}

The proposition gives an exact description even when \(D\) has repeated
factors. Divisor classes and congruence conditions also play a role in
the study of polynomial Pell equations. See Zannier \cite{zannier}.
For a class in the kernel
of \eqref{eq:kernel}, choose a representative divisor and a function
with that divisor, and apply \eqref{eq:class-map}. A different function
with the same divisor changes the norm by a rational square. Changing
the divisor representative by a multiple of \(\divisor(x)\) changes
the norm exponent by an even integer.

\subsection{The rank bound}

Let \(s\) be the number of split places among \(0,\infty\). A split
place contributes two rational points to \(\Sigma\). An inert place
contributes one point of degree two, and a ramified place contributes
one rational point. Hence \(\Div^0_{\Sigma}(C)\) has rank \(s+1\),
and \(H\) has rank \(s\le2\). If at least one place is unramified,
its points appear with coefficient \(1\) or \(-1\) in
\(\divisor(x)\). The divisor \(\divisor(x)\) is then primitive and
\(H\) is free abelian. The kernel in \eqref{eq:kernel} is a
subgroup of \(H\), so the image in \eqref{eq:class-map} has
dimension at most \(s\).

If both places ramify, write \(\Sigma=\{P_0,P_\infty\}\).
Then \(\divisor(x)=2(P_0-P_\infty)\), so \(H\simeq\Z/2\Z\).
Its nonzero class belongs to \(\Lambda\) precisely when \(q=d x\)
for some \(d\in\Q^\times\). To see necessity, choose a function
\(u\) with divisor \(P_0-P_\infty\). Then \(u^2=d x\), since
\(u^2/x\) has zero divisor. As \(x\) has odd order at zero on
\(\mathbb P^1\), \(u\notin \Q(x)\). It follows that \(q\) and
\(d x\) have the same square class in \(\Q(x)\), so squarefreeness
gives \(q=d x\) after adjusting \(d\) by a square. Conversely for
\(q=d x\), \(z\) has the required divisor and generates \(\Lambda\).
Its class passes the congruence in \eqref{eq:kernel} exactly when
\(G\) is a unit of \(R\), because its \(z\)-coefficient is \(1\).
In that case \(D\) is an odd monomial and \(W_D\) is generated by
\([|d|]\), since \(N(z)=-d x\). In all other cases with both places
ramified, \(W_D=0\).

\begin{corollary}\label{cor:split}
Suppose \(D\) is nonsquare in \(\overline{\Q}(x)\). For
\(\dim_{\Ftwo}W_D=2\), both boundary places must split. This
requires even order at zero, even degree, and rational squares
for the coefficients of the lowest and highest powers of \(x\)
in \(D\). In particular, if \(D(0)\ne0\), it must be a rational square.
\end{corollary}

\begin{proof}
The rank bounds show that both places must split. Over the local
Laurent series field at \(0\) or \(\infty\), an element is a square
precisely when its valuation is even and its leading coefficient
is a square. The remaining unit with constant coefficient \(1\)
has a formal square root over \(\Q\).
\end{proof}

There is another necessary condition that also sees repeated
factors. For every nonzero root \(\alpha\) of \(D\), evaluation in
\eqref{eq:norm} gives \(c\alpha^e=A(\alpha)^2\) in \(\Q(\alpha)\).
In particular, if \(D\) has a nonzero rational root \(\alpha\),
then \(W_D\) is contained in the span of \([|\alpha|]\).
More generally, let \(r_{\mathrm{even}}\) be the dimension of the
signed classes \([c]\) realized with \(e\) even. The square roots of
representatives of a basis lie in every nonzero root field
\(\Q(\alpha)\), so \(2^{r_{\mathrm{even}}}\) divides the degree
of each irreducible factor of \(D\) other than \(x\).
If \(W_D\) has dimension two, then \(r_{\mathrm{even}}\ge1\),
since the image in \eqref{eq:class-map} has dimension two and
the parity coordinate has rank at most one.

\section{Geometrically square polynomials}

Now write \(D=dG^2\) with \(d\in\Q^\times\) and \(G\in\Q[x]\).
The two factors \(A+\sqrt d\,GB\) and \(A-\sqrt d\,GB\) of
\eqref{eq:norm} are nonzero monomials \(a x^m\) and \(b x^n\)
over \(\Q(\sqrt d)\).

Suppose first that \(G\) has a nonzero root \(\alpha\). If \(d\)
is nonsquare in \(\Q\), the two factors are conjugate and
\(m=n\). They agree at \(\alpha\), which gives \(a=b\in\Q\)
and \(c=a^2\). Thus \(W_D=0\).

If \(d\) is a square, put \(H_0=\sqrt d\,G\in\Q[x]\) and let
\(H_1\) be the result of removing all powers of \(x\) from \(H_0\).
It is nonconstant. In the algebra \(E=\Q[x]/(H_1)\) the class
of \(x\) is a unit. The integers \(k\) for which \(x^k\in\Q^\times\)
in \(E^\times\) form a subgroup of \(\Z\). If the subgroup is
zero, the congruence \(a x^m=b x^n\) in \(E\) forces \(m=n\)
and \(a=b\), so \(W_D=0\). Otherwise let \(h>0\) be its generator
and write \(q_1\in\Q^\times\) for \(x^h\) in \(E\). The same
congruence gives \(a/b=q_1^{(n-m)/h}\), so the class of
\(|ab|\) lies in the span of \([|q_1|]\). This class occurs. If
\(r=\ord_0(H_0)\), take \(a x^m=x^{r+h}\) and \(b x^n=q_1 x^r\).
Their difference is divisible by \(H_0\), so their half sum
and their half difference divided by \(H_0\) give \(A\) and
\(B\) in \eqref{eq:norm}. If \(H_1\) has a multiple root, the
subgroup is zero, since \(x^h-q_1\) has no multiple nonzero roots
for any positive \(h\).

If \(G\) has no nonzero root, we may absorb a rational square
factor into \(d\) and write \(D=d x^{2r}\). To obtain independent
constants, choose integers \(t_i\) with \(c_i=t_i^2-d>0\) as follows.
Write \(d=a/b\) with coprime integers \(a,b\) and \(b>0\).
At step \(i\) choose a positive even integer \(M\) divisible by
\(ab\) and the primes in the earlier \(c_j\), with \(|abM^2-1|>1\).
A prime \(\ell\mid abM^2-1\) is odd and divides neither \(abM\)
nor any earlier numerator or denominator. Modulo \(\ell\), \(aM\)
is a nonzero root of \(t^2-d\), and exactly one lift modulo
\(\ell^2\) is still a root. Take \(t_i\) sufficiently large in
any other lift. Then \(\ord_\ell(c_i)=1\) while
\(\ord_\ell(c_j)=0\) for \(j<i\). Thus \([c_i]\) is independent
of the earlier classes. The choices \(A_i=t_i x^{r+i}\) and
\(B_i=x^i\) give \eqref{eq:norm} with \(e_i=2r+2i\).
Every specialization at \(t\in\Q^\times\) gives the same field,
since \(D(t)/d=t^{2r}\).

\section{Explicit classes for a squarefree quadratic}
\label{sec:quadratic}

Let \(D=q=a x^2+b x+c_0\) be squarefree, with \(a\ne0\).
Write \(\Delta=b^2-4ac_0\). If both places split, choose
\(\alpha,\beta\in\Q^\times\) with \(\alpha^2=a\), \(\beta^2=c_0\).
Then
\begin{equation}\label{eq:quadratic-generators}
 w_\pm=z-(\alpha x\pm\beta),\qquad
 N(w_\pm)=(\pm2\alpha\beta-b)x.
\end{equation}
Label the two points over zero by \(P_{0,\pm}\), where \(z=\pm\beta\).
Label the points at infinity by \(P_{\infty,\pm}\), where
\(z/x\) tends to \(\pm\alpha\).
Each \(w_\pm\) vanishes at \(P_{0,\pm}\) to order one, since the
other point over zero has nonzero value and its norm has a simple
zero. It has a simple pole at \(P_{\infty,-}\) and is regular
at \(P_{\infty,+}\), where the leading terms cancel.
The norm has a simple pole at infinity, so its order at
\(P_{\infty,+}\) is zero. Hence
\[
 \divisor(w_\pm)=P_{0,\pm}-P_{\infty,-}.
\]
These divisors form a basis of \(H\). Indeed, using
\(P_{\infty,-}\) as base point, they and \(P_{\infty,+}-P_{\infty,-}\)
freely generate \(\Div^0_\Sigma(C)\). The relation from \(x\)
eliminates the last generator. This proves that \(w_+,w_-\)
generate \(S^\times/R^\times\), and gives the formula
\begin{equation}\label{eq:quadratic-classes}
 W_q=\big\langle[|2\alpha\beta-b|],\ [|2\alpha\beta+b|]\big\rangle.
\end{equation}
In particular, for any two positive rational numbers \(u,v\),
we may arrange \(u\ne v\) by multiplying one by a rational square.
Set \(\beta=(u-v)/4\) and
\[
 q=(x+\beta)^2-u x=(x-\beta)^2-v x .
\]
This polynomial has discriminant \(uv\ne0\). By
\eqref{eq:quadratic-classes} its constant classes are generated
by \([u]\) and \([v]\), both realized by positive constants.
Taking \(u=2\) and \(v=3\) proves sharpness in Theorem~\ref{thm:main}.

The construction works in every genus. For any integer \(n\ge1\),
replace \(x\) by \(x^n\) in the preceding polynomial and identities.
The new polynomial is squarefree, since the roots of \(q\) are simple
and nonzero. Its \(2n\) simple roots are the branch points of the
double cover, which has genus \(n-1\) by Riemann--Hurwitz. The norms
\(u x^n\) and \(v x^n\) still occur. If \([u]\) and \([v]\)
are independent, the upper bound in Theorem~\ref{thm:main} makes
their span exactly \(W_{q(x^n)}\).

These polynomials give infinitely many different real quadratic
fields at positive integer arguments. Choose a positive integer \(A\)
such that \(f=A^2q(x^n)\) has integral coefficients and \(A\beta\)
is integral, so \(f(0)=(A\beta)^2\). Given a finite set of primes,
choose a large positive integer \(M\) divisible by every prime in
the set. The integer \(f(f(0)M)/f(0)\) is \(1\) modulo each of
these primes. It is greater than \(1\) for large \(M\), so it has
a prime divisor outside the set. Include the primes dividing the
leading coefficient and discriminant of \(f\) in the set to ensure
a simple root modulo the new prime. Lift that root modulo the
square of the prime so that the valuation of \(f\) is exactly one.
This residue class contains arbitrarily large positive integers,
where \(f\) is positive. Including the prime divisors of the
previously obtained squarefree parts in the set gives a new real
quadratic field at each step.

For completeness, the other squarefree quadratic cases are given
below. The letter \(\alpha\) is used when infinity splits, and
\(\beta\) when zero splits, with the same conventions as above.
If neither place splits then \(H=0\), as infinity is unramified.
If only one splits, \(H\simeq\Z\). In each row the divisor of
the indicated unit generates \(H\).
\[
\begin{array}{@{}lll@{}}
 \toprule
 \text{Boundary types }(0,\infty) & \text{Generator } w & N(w)\\
 \midrule
 (\text{inert},\text{split})
   & z-\alpha x-b/(2\alpha) & \Delta/(4a)\\
 (\text{split},\text{inert})
   & (z-\beta-bx/(2\beta))/x & \Delta/(4c_0)\\
 (\text{ramified},\text{split})
   & z-\alpha x & -b x\\
 \bottomrule
\end{array}
\]
The norm of \(z-f(x)\) is \(f(x)^2-q(x)\). In the first two rows
the divisor is the difference
of the points over the split place, up to sign. Modulo
\(\divisor(x)\), one may make the coefficient at the inert point
zero, so the difference generates \(H\). In the last row the
divisor is \(P_0-P_{\infty,-}\), where \(P_0\) is ramified.
The relation \(2P_0-P_{\infty,+}-P_{\infty,-}=\divisor(x)\)
makes this divisor a generator of \(H\).
Thus in each row \(W_q\) is generated by the square class of
the absolute value of the displayed norm constant. For a squarefree
linear polynomial \(q=b x+c_0\) with \(b\ne0\) and \(c_0=\beta^2\ne0\),
the same argument gives a generator \(z-\beta\) with norm \(-b x\).
If \(c_0\) is nonsquare and nonzero, \(H=0\). The linear case
\(q=b x\) was covered by the calculation with both places ramified.

\subsection{Odd power substitutions preserve the classes}

For any \(D\ne0\) and any odd \(n\ge1\), one has
\(W_{D(x^n)}=W_D\). Substitution gives the inclusion of \(W_D\)
in \(W_{D(x^n)}\). For the reverse, use \(t\) as the original
variable, and set
\[
 \mathcal O=\Q[t,t^{-1}][y]/(y^2-D(t)),\qquad
 \mathcal O'=\mathcal O[x]/(x^n-t).
\]
The latter is the Laurent coordinate ring of the equation
\(y^2=D(x^n)\), and is free of rank \(n\) over \(\mathcal O\).
If \(u\in\mathcal O'\) has \(u\,\sigma(u)=c x^e\), take the
determinant of multiplication by \(u\) over \(\mathcal O\)
and call it \(v\). This determinant commutes with \(\sigma\),
the involution sending \(y\) to \(-y\), and is multiplicative.
Thus \(v\,\sigma(v)=c^n t^e\), using that multiplication by
\(x\) has determinant \((-1)^{n+1}t=t\).
After clearing Laurent denominators, \(v\) realizes the class
\([|c|^n]=[|c|]\) for \(D\). For even powers the inclusion can be
strict. For example \(W_{1+x}=0\), while \(W_{1+x^2}\) is
generated by \([2]\) by \eqref{eq:quadratic-classes}.

\subsection{A repeated factor can remove both classes}

Take
\[
 q=(3-3x)^2-8,\qquad z^2=q,\qquad u=(3-3x+z)/2.
\]
Then \(N(u)=2\) and \(N(u-1)=3x\), an instance of the two-norm
construction in \cite[\S3]{reiter1985}. The classes of \(u\)
and \(u-1\) generate \(S^\times/R^\times\). In fact, for
\(\alpha=3\) and \(\beta=1\) in
\eqref{eq:quadratic-generators}, we have \(w_-=2(u-1)\)
and \(w_+w_-=-12x\,u\).

Set \(G=x-3\). Reduction modulo \(GS\) gives the field
\(\Q(\sqrt 7)\), since \(q(3)=28\). The images of \(u\) and
\(u-1\) are \(-3+\sqrt7\) and \(-4+\sqrt7\). Let \(\rho\)
and \(\eta\) be the ratios of these elements to their conjugates.
At the prime above \(3\) with \(\sqrt7\equiv1\), the ratio
\(\rho\) has valuation zero and \(\eta\) has positive valuation.
Indeed, \(3\) splits in \(\Q(\sqrt7)\), and among
\(-4+\sqrt7\) and \(-4-\sqrt7\) only the first vanishes at
that prime. Also \(0<\rho<1\) in the real embedding with
\(\sqrt7>0\). If \(u^m(u-1)^n\) reduces to a rational scalar,
then \(\rho^m\eta^n=1\). The valuation gives \(n=0\), and the
real embedding then gives \(m=0\). Consequently
\[
 W_{(x-3)^2q}=0,
 \qquad
 W_q=\langle[2],[3]\rangle .
\]
The two polynomials have the same quadratic function field and
the same square classes at both boundary places. The unit group
on the normalization detects \(W_q\), and the additional
congruence detects the change in \(W_{(x-3)^2q}\).

\section{Consequences for specialization}

The preceding bounds prove Theorem~\ref{thm:main}. In particular,
no nonexceptional nonconstant polynomial \(D\) yields three independent
constants in the sense of Reiter's question.

The divisor description also bounds the rank of the generators
themselves. For \(D\) nonsquare in \(\overline{\Q}(x)\) and
three solutions \(u_i=A_i+B_i\sqrt D\), there is a nonzero
integer vector \((n_1,n_2,n_3)\) with
\[
 \prod_{i=1}^3 u_i^{n_i}\in R^\times.
\]
Indeed their images in \((R+GS)^\times/R^\times\) lie in a
group of rank at most two. At any rational \(t\ne0\) where
\(D(t)\) is nonsquare, the values \(u_i(t)\) are nonzero
and the relation specializes to a product in \(\Q^\times\).
At a split rational prime \(p\), subtracting the valuations at
the two prime ideals above \(p\) annihilates this rational product.
Thus the same integer
relation holds for the vectors of valuation differences at all
split primes. The obstruction applies to generators from the
given identities. Principal split primes arising only after
specialization remain outside its scope.

\subsection{A fixed base curve}

The boundary argument also applies when the parameter lies on a
curve and integrality restricts the places at which the functions
can have poles. The following statement separates the effect of a
fixed set of denominator primes from that of bounded denominators.

\begin{proposition}\label{prop:curve}
Let \(C_0\) be a smooth projective geometrically integral curve over
\(\Q\), let \(F=\Q(C_0)\), and let \(L/F\) be a quadratic extension
whose smooth projective curve is geometrically integral. Take
\(u_1,\ldots,u_k\in L^\times\), and let \(\mathcal F\) be the
collection of their traces, norms, and inverse norms in \(F\).
Suppose that for a fixed finite set of primes \(S_0\) there are
infinitely many \(P\in C_0(\Q)\) at which all the functions in
\(\mathcal F\) take values in \(\Z[S_0^{-1}]\).
Then the classes of the \(u_i\) in \(L^\times/F^\times\) generate
a group of rank at most two. If all those values have denominators
dividing a fixed integer, the rank is at most one.
\end{proposition}

\begin{proof}
If all the functions in \(\mathcal F\) are constant, each \(u_i\)
is algebraic over \(\Q\) and so belongs to \(\Q^\times\).
Otherwise let \(T\) be the union of the poles of the functions in
\(\mathcal F\). The morphism from \(C_0\) to the product of
projective lines with those functions as coordinates is finite onto
its image, since it is proper with finite fibers. Over the affine
chart where all the coordinates are finite, this shows that the
coordinate ring of \(C_0\setminus T\) is integral over the
\(\Q\)-algebra generated by \(\mathcal F\). Choose finitely many
ring generators and a monic relation for each over this algebra.
Enlarging \(S_0\) by a finite set accounts for the denominators of
the rational coefficients in these relations. At each of the
given points, the generators then take values integral over
\(\Z[S_0^{-1}]\), hence in \(\Z[S_0^{-1}]\).
Siegel's theorem on integral points (see \cite[p.~705]{corvaja-zannier})
implies that \(C_0\) has genus zero and \(T\) consists of at most
two geometric points.

Assume now that the denominators of the values of \(\mathcal F\)
are uniformly bounded. If \(T\) contains two distinct rational
points, choose a coordinate \(x\) with those points at \(0,\infty\).
Both \(x\) and \(x^{-1}\) are integral over the algebra generated
by \(\mathcal F\). When their monic equations are evaluated at the
given points, the coefficients also have uniformly bounded
denominators, since they are fixed polynomials in the given values.
The rational root theorem after clearing these denominators gives
uniform bounds for the denominators of \(x(P)\) and \(x(P)^{-1}\).
Thus \(x(P)\) has bounded numerator and denominator, contradicting
infinitude. In this case \(T\) has at most one closed point over
\(\Q\).

Write \(\sigma\) for the nontrivial automorphism of \(L/F\).
Outside the inverse image of \(T\), each \(u_i\) is integral and
its norm is a unit, by the monic equation from the trace and norm.
Thus the divisor of \(u_i/\sigma(u_i)\) is supported over \(T\).
The involution negates this divisor. Each split closed point of
\(T\) contributes one generator to the group of such divisors,
and the other points contribute none. On the quotient by
\(F^\times\), the kernel of the divisor map \(u\mapsto
\divisor(u/\sigma(u))\) has order at most two. Indeed, a zero
divisor makes \(u/\sigma(u)\) a constant in \(\Q^\times\),
necessarily \(1\) or \(-1\), and the value \(1\) gives \(u\in
F^\times\). The two rank bounds follow from the counts of
closed points in \(T\).
\end{proof}

For example, suppose two fixed elements \(u_1,u_2\) on such a
cover specialize at infinitely many of the same rational points
to generators of prime ideals over two distinct fixed split
rational primes. Their traces are integers, and their norms are
the corresponding primes up to sign. The denominators of all
values in \(\mathcal F\) are therefore bounded. The proposition
gives a nonzero integer relation modulo \(F^\times\), which
specializes modulo \(\Q^\times\) after omitting finitely many
points. But the valuation differences at the two split primes
form a diagonal matrix with diagonal entries \(\pm1\).
This rules out the relation. In particular the hypothesis of
fixed functions is essential when applying the obstruction to
families where one chooses generators separately in each
specialized field.

\end{document}